\documentclass{article}
\usepackage[english]{babel}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsfonts,amssymb,amsthm,enumitem,comment}
\usepackage{graphicx}
\usepackage[colorinlistoftodos]{todonotes}
\usepackage{geometry}
\PassOptionsToPackage{hyphens}{url}
\usepackage{hyperref}
\usepackage[initials,nobysame]{amsrefs}

\BibSpecAlias{misc}{webpage}
\usepackage{cleveref}
\usepackage{tikz}
\usepackage{relsize}
\usetikzlibrary{math, calc, arrows.meta}
\usepackage[final]{showlabels}
\hypersetup{hidelinks,pdftitle={Everywhere unbalanced point sets in the plane},pdfauthor={}}
\usepackage{microtype}
\newcommand{\floor}[1]{\left\lfloor #1 \right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1 \right\rceil}

\newcommand{\RR}{\mathbb{R}}

\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\cL}{\mathcal{L}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{problem}[theorem]{Problem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{conjecture}{conjecture}{conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{claim}{claim}{claims}
\Crefname{claim}{Claim}{Claims}
\crefname{observation}{observation}{observations}
\Crefname{observation}{Observation}{Observations}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{problem}{problem}{problems}
\Crefname{problem}{Problem}{Problems}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}

\AddToHook{env/theorem/begin}{\crefalias{theorem}{theorem}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/claim/begin}{\crefalias{theorem}{claim}}
\AddToHook{env/observation/begin}{\crefalias{theorem}{observation}}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/problem/begin}{\crefalias{theorem}{problem}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}

\DeclareMathOperator{\slope}{slope}
\newcommand{\eps}{\varepsilon}
\newcommand{\imby}{\operatorname{imb}}
\newcommand{\BW}{\mathcal W}
\newcommand{\BD}{\mathcal D}
\definecolor{chord}{RGB}{30,69,117}
\definecolor{meet}{RGB}{149,55,18}
\definecolor{guide}{RGB}{57,110,87}
\tikzset{pt/.style={circle,fill=black,inner sep=1.15pt},
  pathline/.style={chord,line width=1.0pt,line join=round},
  crossing/.style={meet,line width=.65pt},
  auxline/.style={densely dashed,black!65,thin}}

\title{Everywhere unbalanced point sets in the plane}
\author{Contributed by Jeck Lim\thanks{Institute for Applied Mathematics, University of Bonn, 53115 Bonn, Germany. Email: \texttt{jlim@uni-bonn.de}. Supported by the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) under Germany's Excellence Strategy -- EXC-2047/2 -- 390685813.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
    We prove that, for every sufficiently large $n$, there is a set of $n$ points in the plane such that, for every line through at least two of the points, the numbers of points strictly on its two sides differ by at least
    \[
        \log_2\log_2 n-2\log_2\log_2\log_2 n-O(1).
    \]
    This disproves the Kupitz--Perles conjecture and matches, up to a constant factor, an upper bound of Pinchasi. It also gives a straight-line analogue of a result of Conlon and Lim for generalised configurations.
\end{abstract}

\setcounter{tocdepth}{1}

\section{Introduction}\label{sec:intro}

How evenly can one divide a set of $n$ points in the plane by a line through two of the points? If no three are collinear, a line through a vertex of the convex hull can be rotated until it divides the other points as evenly as parity permits. Collinearities change the problem. Several points may pass from one side to the other at once and, at the instant they do so, none of them counts towards either side.

For a finite set $S\subset\RR^2$ and a line $\ell$ with open half-planes $\ell^+$ and $\ell^-$, write
\[
    \imby_S(\ell)=\big|\,|S\cap\ell^+|-|S\cap\ell^-|\,\big|.
\]
We say that $\ell$ is \emph{spanned} by $S$ if it contains at least two points of $S$. We call $S$ \emph{$k$-unbalanced} if every line spanned by $S$ has imbalance at least $k$. Following Pinchasi~\cite{P03}, put
\[
    \mu(n)=\max_{|S|=n}\ \min_{\ell\ \mathrm{spanned\ by}\ S}\imby_S(\ell)
    \qquad(n\ge 2).
\]
We also write $N(k)$ for the least size of a noncollinear $k$-unbalanced set, taking $N(k)=\infty$ if no such set exists.

Kupitz~\cite{K79} conjectured that $\mu(n)\le 1$. In 1984, Erd\H{o}s~\cite{E84}*{p.~133} recorded this conjecture and asked whether one could at least bound $\mu(n)$ by an absolute constant. The latter question is often attributed to Kupitz and Perles~\cite{Ka10}. Alon~\cite{A02} found a set of $12$ points with minimum imbalance $2$ (see also \cite{P03}*{Figure~1}). Brass, Moser and Pach~\cite{BMP05}*{Section~7.3, Problem~16} ask whether $2$ suffices, while Green~\cite{G25}*{Problem~75} asks the same question with $100$ in place of $2$. In the other direction, Pinchasi~\cite{P03} proved that $\mu(n)=O(\log\log n)$.

There has also been progress on small configurations. Subercaseaux, Mackey, Qian and Heule~\cite{SMQH26} showed that Alon's example is smallest possible and determined the minimum odd size of a $2$-unbalanced set to be $21$. More recently, Subercaseaux~\cite{S26} announced a $3$-unbalanced set of $123$ points, in joint work with Qian, Przybocki and Heule.

In a generalised configuration the spanned lines are replaced by two-way unbounded simple curves called pseudolines. Any two pseudolines meet at most once and every pair of points lies on a unique pseudoline. Pinchasi's argument applies in this setting as well. Conlon and Lim~\cite{CL25}*{Theorem~1.2} constructed generalised configurations attaining minimum imbalance of order $\log\log n$ and conjectured that the minimum imbalance could be made arbitrarily large with straight lines~\cite{CL25}*{Conjecture~5.1}. We prove the following.

\begin{theorem}\label{thm:main}
    For every sufficiently large integer $n$, there is a set of $n$ points in $\ZZ^2$ such that every spanned line has imbalance at least
    \[
        \log_2\log_2 n-2\log_2\log_2\log_2 n-O(1).
    \]
    In particular, $\mu(n)=\Theta(\log\log n)$.
\end{theorem}

We obtain \Cref{thm:main} from the following quantitative construction. Throughout, $\ln$ denotes the natural logarithm.

\begin{theorem}\label{thm:construction}
    For every positive integer $k$ there is a noncollinear $k$-unbalanced set $S\subset\ZZ^2$ with
    \[
        \ln |S|\le 12(\ln 2)^2 k^2 2^k+O(k2^k).
    \]
\end{theorem}

Together with Pinchasi's upper bound on $\mu(n)$, this shows that $N(k)=2^{2^{\Theta(k)}}$. We give an explicit upper bound on $N(k)$ valid for $k\ge3$ in \eqref{eq:explicit}.

There is a second formulation of the problem in which one asks for many points on \emph{each} side. For a positive integer $t$, let $f(t,t)$ be the largest size of a noncollinear planar point set with no spanned line having at least $t$ points in each open half-plane. Pinchasi~\cite{P03}*{Theorem~1.2} proved that $f(t,t)\le 2t+O(\log\log t)$, from which his bound on $\mu(n)$ follows. Kupitz and Perles conjectured that the error is bounded~\cite{P03}*{Conjecture~7.1}. See also \cite{BMP05}*{Section~7.3, Problem~15} for a more precise question.

\begin{corollary}\label{cor:both}
    We have $f(t,t)=2t+\Theta(\log\log t)$. More precisely,
    \[
        f(t,t)\ge 2t+\log_2\log_2 t-2\log_2\log_2\log_2 t-O(1).
    \]
\end{corollary}
\begin{proof}
    Take $a=\floor{\log_2\log_2 t-2\log_2\log_2\log_2 t-C}$, where $C$ is a sufficiently large absolute constant. By \Cref{thm:main}, for large $t$ there is an $a$-unbalanced set of $2t+a$ points. A spanned line with at least $t$ points on each side would have imbalance at most $a-2$, since at least two points lie on the line.
\end{proof}

\subsection{Outline of the proof}

The method of allowable sequences of Goodman and Pollack~\cites{GP80,GP84} records the order of the projections of a point set onto a rotating line. A collinearity gives a reversal of a consecutive block. If the block occupies positions $i$ to $j$, the imbalance is $|i+j-n-1|$. Pinchasi~\cite{P03}*{Section~4} studies the reversals which contain both middle positions. In the other direction, the shifting and reflection operations of Conlon and Lim~\cite{CL25}*{Lemmas~2.6 and~2.7} move elements through the middle using reversals whose centres are far from the middle. An allowable sequence need not be realisable by points~\cite{GP80}. We construct a new sequence by drawing its dual lines directly.

In the dual plane, sweep a vertical line across an arrangement of straight lines. We prescribe the lines occupying a small interval of consecutive ranks near the middle. On a short interval of the sweep, these lines are chords of a convex or concave chain indexed by nested dyadic intervals. At certain vertices all the middle lines end their prescribed intervals and are replaced at once. We call such a vertex a \emph{junction}. If one additional line crosses upwards through a junction and another crosses downwards, neither the ranks after the junction nor the imbalance there changes. This leaves us free to send many lines through the same junction.

The difficulty is that each chord is part of a complete straight line. We have to control where its two extensions go. Suppose that a drawing has $m$ junctions which we can use again. We draw a long convex chain to its right, making each of the new chord lines pass through a different one of these junctions. This creates about $m/2^{k-1}$ new junctions while retaining the original $m$. To make room for this chain, many old lines must cross the middle ranks twice more, once before the chain and once after it. Giving each such crossing a separate junction would cost more than we gain.

We overcome this by first making $q^2$ copies of the old drawing. In each column the copies of an old line concur on one concave chain, and in each row they concur on a second concave chain. Thus the number of available junctions is multiplied by $q^2$, whereas the number of crossing sites needed on each new chain is multiplied by only $q$. The new concave chains themselves introduce lines which must cross the convex chain. We build the latter backwards, using the first intersection with any remaining line to determine the next junction. This avoids imposing any spacing condition on the points of concurrence.

We give the rank calculation in \Cref{sec:ranks} and construct the affine maps in \Cref{sec:array}. The backwards construction is in \Cref{sec:backwards}. In \Cref{sec:step} we iterate the construction on a bounded interval, leaving some chords undrawn. We count the junctions in \Cref{sec:count} and complete the two ends of the sweep in \Cref{sec:finish}.

\subsection*{Statement of AI use}
GPT-6.2 Astra obtained the first construction of $k$-unbalanced point sets for arbitrarily large $k$, with number of points $n$ a tower of twos of height $2^{O(k)}$. GPT-6.3 Astra subsequently refined the construction to obtain the bounds in this paper.
Apart from this statement, the paper was written entirely by GPT-6.3 Astra. The contributing author intends to digest the proof in detail and write a proper exposition in the future.

\section{The middle ranks}\label{sec:ranks}

We use the duality
\[
    (X,Y)\ \longleftrightarrow\ z=Y-xX.
\]
We call a line in the $(x,z)$-plane a \emph{wire} and refer to $x$ as time. At an intersection $(x,z)$ the numbers of wires strictly above and strictly below are the two side counts for the line $Y=xX+z$. A vertical spanned line corresponds to a parallel class of at least two wires. Its side counts are the numbers of wires of strictly smaller and strictly larger slope. In particular, we have to check parallel classes even if all finite intersections have already been dealt with.

Fix $k\ge 3$. The following three numbers will occur throughout the proof.
\begin{equation}\label{eq:j}
    j=2^k-1,\qquad J=2j,\qquad g=2^{k-1}-1.
\end{equation}

\subsection{Dyadic chords}

\begin{definition}\label{def:block}
    A \emph{block of width $w$} consists of vertices $P_0,\ldots,P_{2^{w-1}}$ in strictly increasing order of time. For each dyadic interval of indices
    \[
        [a2^i,(a+1)2^i]\subseteq[0,2^{w-1}],\qquad 0\le i<w,
    \]
    we take the complete line through the corresponding pair of vertices. We call such a line a \emph{chord}. The block is \emph{upper} if the slopes of the successive edges strictly decrease and \emph{lower} if they strictly increase.
\end{definition}

The chord joining the two endpoints of a block is its \emph{root}. The $w$ chords starting at the first vertex are its \emph{entries} and the $w$ ending at the last vertex are its \emph{exits}. We concatenate blocks by identifying consecutive endpoints, called \emph{junctions}. A \emph{cell} consists of two blocks of width $k$ of the same type, with the strict order of the edge slopes continuing across their common junction. Thus a cell has $J$ chords, as illustrated in \Cref{fig:cell}. Its full secant is omitted. This allows us to prescribe both endpoints of a cell even when the line through them is already in use.

\begin{figure}[htbp]
    \centering
    \begin{tikzpicture}[x=1.08cm,y=1cm,>=Stealth,font=\small]
        \foreach \i in {0,...,8} {
                \coordinate (P\i) at (\i,{2.32-0.134*(\i-4)^2});
            }
        \fill[chord!10] (P0) -- (P1) -- (P2) -- (P3) -- (P4) -- cycle;
        \fill[chord!10] (P4) -- (P5) -- (P6) -- (P7) -- (P8) -- cycle;
        \draw[pathline] (P0)--(P1)--(P2)--(P3)--(P4)--(P5)--(P6)--(P7)--(P8);
        \draw[chord] (P0)--(P2)--(P4)--(P6)--(P8);
        \draw[chord] (P0)--(P4)--(P8);
        \draw[crossing,->] (3.3,1.3)--(P4)--(4.7,3.34);
        \draw[crossing,->] (3.3,3.34)--(P4)--(4.7,1.3);
        \draw[auxline] (1.45,.45)--(1.45,2.1);
        \foreach \i in {0,...,8} {\node[pt] at (P\i) {};}
        \node[above=7pt] at (P4) {$P_4$};
        \node[below] at (P0) {$P_0$};
        \node[below] at (P8) {$P_8$};
        \node[below] at (1.45,.45) {$x$};
    \end{tikzpicture}
    \caption{An upper cell for $k=3$. The vertical line meets three active chords. At $P_4$ all three are replaced. The two arrows show an additional pair of wires crossing in opposite directions. Only the prescribed segments of the chord lines are shown.}
    \label{fig:cell}
\end{figure}

A chord is \emph{active} in the interior of its time interval. Between consecutive vertices of a block of width $w$, precisely $w$ chords are active, one for each length. We refer to these wires as the \emph{band}. A wire other than the chords of the current block is called an outside wire.

\begin{lemma}\label{lem:order}
    Between successive vertices of an upper block, the active chords are ordered from bottom to top by decreasing length of their index intervals. All inactive chords of the block are strictly above them. In a lower block both orders are reversed.
\end{lemma}
\begin{proof}
    By strict concavity the line through two vertices of an upper block lies below every intervening vertex and above every vertex outside their interval. For two nested intervals compare the two lines at the endpoints of the smaller interval. For two intervals with disjoint interiors compare them at the endpoints of the active one. Dyadic intervals admit no other possibility. Reflection gives the lower case.
\end{proof}

We will often use the same \emph{endpoint test} for an outside wire. To place it above the band on a block, it suffices to put it strictly above all the vertices, allowing equality at a junction if it differs from the incident chords. Indeed, one need only compare it at both endpoints of each chord. If equality holds at both endpoints of the block, the wire coincides with the root, so this exception cannot occur. For a cell the line through its two endpoints can lie strictly above or below the band throughout the interior, since no chord joins them.

The first and last blocks of our sweep are unbounded. For the first block we replace the leftmost vertex by an endpoint at $-\infty$ and prescribe $k$ parallel entries of slope $s$. For the last block we do the same at $+\infty$ with parallel exits. Comparisons at an infinite endpoint are by slope, with intercepts deciding between parallel lines. We construct these blocks explicitly in \Cref{sec:finish}.

\subsection{Counting at a junction}

At a junction we distinguish the exits of the preceding block and the entries of the following block. Any further wire through the junction will be called a \emph{transit}. An upward transit has slope greater than all these entries and exits, and a downward transit has slope smaller than all of them. Thus an upward transit comes from below the band and leaves above it.

\begin{lemma}\label{lem:rank}
    Suppose that blocks cover the time axis, with distinct chord lines, and the first and last blocks are upper of width $k$. Assume the following.
    \begin{enumerate}[label=\textup{(\roman*)}]
        \item Upper blocks have width $k$ and lower blocks have width $k$ or $k-1$. A block immediately following an upper block has width $k$. The comparisons of \Cref{lem:order} hold also in the unbounded blocks.
        \item On the open interval of each block every outside wire stays strictly on one side of the band, including at the internal vertices.
        \item At a junction following an upper block all entries have smaller slopes than all exits. Following a lower block they have larger slopes. All transits are upward or downward. If $w$ chords end and $v$ begin, the numbers $u$ and $d$ of upward and downward transits satisfy
        \begin{equation}\label{eq:transit}
            u-d=w-v.
        \end{equation}
        \item The initial entries and final exits are the only wires of slope $s$. Every final exit has larger intercept than every initial entry.
    \end{enumerate}
    Then the dual point set is $k$-unbalanced.
\end{lemma}

\begin{proof}
    We first check that the number of wires strictly below the band at an ordinary time is constant. At a vertex internal to a block the same number of chords end as begin, all on the same side of the continuing chords. After an upper block the entries come from above and the exits go above, and $u=d$. After a lower block the $v$ entries and $u$ upward transits below the band are replaced by the $w$ exits and $d$ downward transits. These numbers agree by \eqref{eq:transit}.

    Write $a$ and $b$ for the numbers of wires of slopes smaller and larger than $s$, respectively. At the two ends of the sweep the numbers below the band are $b$ and $a+k$. Hence $b=a+k$, the total number of wires is $2b+k$, and the class of slope $s$ has imbalance $k$. For a parallel class of size $c\ge2$ of slope greater than $s$ the imbalance is at least $(a+2k)-(b-c)=k+c$. For slope less than $s$ the corresponding bound is $(b+2k)-(a-c)=3k+c$.

    For clarity, the following are the strict counts at finite vertices. In the first two rows, $r$ chords end and $r$ begin.
    \[
        \begin{array}{l|cc}
                                        & \text{below} & \text{above} \\ \hline
            \text{internal, upper}      & b+k-r        & b-r          \\
            \text{internal, lower}      & b-r          & b+k-r        \\
            \text{junction after upper} & b-u          & b-k-u        \\
            \text{junction after lower} & b-v-u        & b+k-v-u
        \end{array}
    \]
    For example, in the last row $v+u$ of the wires below the band on the left pass through the junction. The count above then follows by subtracting the $w+v+u+d$ incident wires and using \eqref{eq:transit}.

    Every remaining intersection is exterior to the band. At an intersection on the upper side there are at most $(b+1)-2=b-1$ wires strictly above the intersection, and at least $b+k-1$ below it. An intersection on the lower side has at most $b-2$ wires below and at least $b+k$ above. The same inequalities hold at a time shared with a vertex, by looking immediately to one side. This proves the lemma.
\end{proof}

We impose \eqref{eq:transit} only at the end. At each junction add the requisite number of wires of sufficiently large positive or negative slope through that point. Since the other finite vertices have different times, each new wire has the required strict signs at all of them. At infinity compare with $s$. The endpoint test now applies, and the new slopes may be chosen distinct. We call these additional wires \emph{compensating wires}. In particular we may use the same junction for several transits prescribed at different stages.

\subsection{Constructing the chords}\label{sec:splitting}

Order the chords of a block or cell by the midpoints of their \emph{index} intervals. These midpoints are distinct. The following elementary observation will let us construct blocks with prescribed incidences. We write $\slope(PQ)$ for the slope of the secant of $P,Q$ and $\slope(\ell)$ for the slope of a line.

\begin{lemma}\label{lem:split}
    Given two endpoints of a cell, prescribe strictly decreasing slopes for the chords in midpoint order. If the two root slopes straddle the full secant slope, these data determine an upper cell. For an upper block the corresponding assertion holds if its prescribed root slope equals the secant slope. For lower cells and blocks use increasing slopes.
\end{lemma}
\begin{proof}
    Intersect the two root lines through the endpoints. Their intersection is strictly between the endpoints in time by the straddling condition. Repeat on each half. At all further splits the parent midpoint lies between the child midpoints, so the two slopes automatically straddle the parent slope. Finally the unit edge slopes have the required order.
\end{proof}

The proof also works if a chord must contain a prescribed target instead of having a prescribed slope. At each endpoint use the line to the target. For a split of a parent with a target, compare the left child's slope with the parent's at the left endpoint and the right child's slope with the parent's at the right endpoint. Thus it suffices that the target slopes have the required order \emph{when viewed from the same vertex}. Comparing successive unit edges at their common vertex gives the strict order of the edge slopes. We will use the identity
\begin{equation}\label{eq:target}
    \slope(QV)-\slope(QU)
    =\frac{x_V-x_U}{x_V-x_Q}\big(\slope(UV)-\slope(QU)\big).
\end{equation}
Here and throughout we write a point $Q$ as $(x_Q,z_Q)$.

We record two useful choices. First, between successive points on any strictly concave polygonal graph we can insert whole upper cells. Choose all slopes within a small open interval about the relevant secant, with the two roots straddling it and successive intervals disjoint and decreasing. Second, we can start an upper cell $AB$ with arbitrarily steep entries. Take a guide line through $B$ strictly above $A$. Prescribe very large positive slopes for the entries, the shorter entries steeper, and all other slopes in decreasing midpoint order very close to the guide slope. At the first split the root slopes straddle $\slope(AB)$. At a split of an entry the left child is steeper than the parent and the right child has slope near the guide slope. All other splits are ordinary. The unit slopes strictly decrease. Apart from $A$, the vertices are as close to the guide as desired, since one can follow the unit edges other than the first backwards from $B$. In particular, all nonentry lines can be made arbitrarily close to the guide in both slope and intercept.

\section{An array of affine copies}\label{sec:array}

Throughout the construction we use the line $H$ with equation $z=x$. Parts of the drawing will be left on $H$ temporarily. Our aim here is to place many small copies of a drawing near $H$, keeping control of where their nearly horizontal wires intersect. Fix $0<\omega\le 1$ and write
\[
    W=(1,0),\qquad D=(2,0),\qquad
    U=x-1+z/\omega,\qquad V=x/2-1-z/6.
\]
Thus $U=0$ and $V=0$ have slopes $-\omega$ and $3$ respectively. All approximations in this section may depend on $\omega$.

For a single line $\ell$ we want the incidence pattern of \Cref{fig:array}. The point of the next lemma is that \emph{the same affine maps} give this pattern simultaneously for every $\ell$ in a finite family. Moreover, the combined lists of points have the strict curvature needed to insert upper cells.

\begin{figure}[htbp]
    \centering
    \begin{tikzpicture}[x=1.22cm,y=1.65cm,font=\small]
        \coordinate (W1) at (-.63,.65);
        \coordinate (W2) at (0,.067);
        \coordinate (W3) at (.63,-.65);
        \coordinate (D1) at (5.76,-.76);
        \coordinate (D2) at (6,.045);
        \coordinate (D3) at (6.24,.69);
        \foreach \i in {1,2,3} {
                \draw[thin,chord] (W1)--(D\i);
                \draw[thin,guide] (W2)--(D\i);
                \draw[thin,meet] (W3)--(D\i);
            }
        \draw[black!70,densely dashed,semithick] (W1)--(W2)--(W3);
        \draw[black!70,densely dashed,semithick] (D1)--(D2)--(D3);
        \foreach \i in {1,2,3} {
                \node[pt,label=left:{$W^{(\i)}(\ell)$}] at (W\i) {};
                \node[pt,label=right:{$D^{(\i)}(\ell)$}] at (D\i) {};
            }
    \end{tikzpicture}
    \caption{The nine images of one line for $q=3$, with the vertical scale exaggerated. The line in position $(i,j)$ joins $W^{(j)}(\ell)$ to $D^{(i)}(\ell)$. A whole column crosses at the former point and a whole row at the latter.}
    \label{fig:array}
\end{figure}

\begin{lemma}\label{lem:array}
    Fix $q\ge 2$ and $2<L<L'<3$. For any prescribed positive tolerance there is an $\eta>0$ with the following property. Let $\cL$ be a finite nonempty family of lines with distinct slopes in $(-\eta,\eta)$. After a sufficiently small homothety about the origin, there are $q^2$ orientation-preserving affine maps $\Phi_{ij}$, as close to the identity as prescribed, with the following properties.
    \begin{enumerate}[label=\textup{(\roman*)}]
        \item For each $\ell\in\cL$ and fixed $j$, the $q$ images $\Phi_{ij}(\ell)$ concur at a point $W^{(j)}(\ell)$ near $W$. For fixed $i$ they concur at a point $D^{(i)}(\ell)$ near $D$.
        \item The $q|\cL|$ points near $W$ have distinct times and form a strictly concave chain with slopes near $-\omega$. The analogous statement holds near $D$ with slopes near $3$.
        \item The slopes of the $q^2|\cL|$ image lines are mutually distinct and near zero. Slopes greater than $L'$ go to slopes greater than $L$, and time increases on every line of slope at least $-1$.
    \end{enumerate}
    All the stated approximations can be made within the prescribed tolerance. The images of the origin have distinct times close to zero. The maps are small perturbations of maps preserving $H$, with the perturbation chosen arbitrarily small \emph{after} the homothety. Thus any fixed bounded drawing containing the lines as chords can be shrunk with them so that the copies of its vertices lie in disjoint time intervals.
\end{lemma}

\begin{proof}
    Take real numbers $A_i<0$ and $B_j>0$, $1\le i,j\le q$, such that the $q^2$ values of $A_i+B_j$ are distinct, and likewise for $A_i+B_j/2$. This excludes only finitely many hyperplanes. Put $a=\delta A_i$ and $b=\delta B_j$ for a small $\delta>0$. We use a second small parameter $\eps$. The parameters $X,Y$ of the map in position $(i,j)$ are defined by
    \begin{equation}\label{eq:grid}
        X=a-\eps a^2Y/4,\qquad Y=b-\eps b^2X/4.
    \end{equation}
    These equations have a unique solution for small $\eps$. At $\eps=0$ they give a rectangular grid. The small changes in the directions of its rows and columns will give the required curvature.

    Define $\Phi_{ij}$ by specifying its inverse
    \[
        (x,z)\longmapsto (x+T-\eps(X-Y)z,z+T),
        \qquad T=XU+YV.
    \]
    Equivalently, a line with equation $E=z-mx-c=0$ is sent to the line
    \begin{equation}\label{eq:map}
        E+XF+YG=0,\qquad
        F=(1-m)U+\eps m z,\quad G=(1-m)V-\eps m z .
    \end{equation}
    These are affine maps close to the identity. Substituting either equation of \eqref{eq:grid} into \eqref{eq:map} shows the reason for using a grid. The column and row points are respectively the solutions of
    \begin{equation}\label{eq:concurrent}
        \begin{array}{lll}
            W^{(j)}(\ell)\colon & E+bG=0, & F-\eps b^2G/4=0, \\
            D^{(i)}(\ell)\colon & E+aF=0, & G-\eps a^2F/4=0.
        \end{array}
    \end{equation}
    The intersections are transverse near the limiting positions $W,D$.

    \paragraph{Separation and slopes.}
    First set $\eps=0$. The inverse is translation along $H$ by a variable amount $T=P x+Rz-a-b$, where $P=a+b/2$ and $R=a/\omega-b/6<0$. The image of the origin lies on $H$ at time $(a+b)/(1+P+R)$. These times are distinct for small $\delta$. The factor by which the forward map changes time on a line of slope $m$, and the new slope, are respectively
    \[
        \frac{1+(1-m)R}{1+P+R},\qquad
        \frac{m-(1-m)P}{1+(1-m)R}.
    \]
    The first is positive for $m\ge-1$. The second is strictly increasing there, and its value at $L'$ tends to $L'$ as $\delta\to0$. For $m$ close to zero the new slope is $-P+O(\delta^2+|m|)$. Taking $\delta$ small and then $\eta$ sufficiently small compared with $\delta$ separates the slope ranges from different copies. Within a copy distinct slopes remain distinct. The time factor, as a function of $m$, has positive linear coefficient and is positive at $-1$. Thus the assertions for the whole unbounded range of slopes persist for small $\eps$.

    \paragraph{Curvature within a column or row.}
    At $\eps=0$ all the column points lie on $U=0$ and all the row points on $V=0$. We must check that a common perturbation bends both lists in the correct direction. First take $c=0$ and write $t=m/(1-m)$. At a column point, \eqref{eq:concurrent} gives
    \[
        U/\eps=\tfrac14 b^2(V-\eps tz)-tz.
    \]
    At a row point it gives $V/\eps=\tfrac14 a^2(U+\eps tz)+tz$. The right hand sides extend smoothly to $\eps=0$, even if the intercept is allowed to vary. Eliminating $t$ at $c=\eps=0$ gives the limiting transverse coordinates
    \begin{align*}
        u_b(z) & =\tfrac14 b^2 V-\frac{z(z+bV)}{x-z},
               & x                                    & =1-z/\omega, \\
        v_a(z) & =\tfrac14 a^2 U+\frac{z(z+aU)}{x-z},
               & x                                    & =2+z/3.
    \end{align*}
    Indeed $t=(z+bV)/(x-z)$ in the first equation and $t=(z+aU)/(x-z)$ in the second. Within either group, $z$ increases strictly with $m$ for small parameters, since the limiting derivatives at the origin in parameter space are $1$ and $2$. Also $u_b''(z)\to-2$ and $v_a''(z)\to1$ as $a,b,z\to0$.

    \paragraph{Curvature between groups.}
    Put $z=\delta Z$ and divide the two limiting transverse coordinates by $\delta^2$. The limiting positions and first derivatives as $\delta\to0$ and $\eta/\delta\to0$ are
    \[
        \begin{array}{c|ccc}
                    & Z     & \text{scaled value} & \text{derivative in } Z \\ \hline
            W^{(j)} & B_j/2 & -B_j^2/8            & -B_j/2                  \\
            D^{(i)} & -A_i  & A_i^2/4             & -A_i/2 .
        \end{array}
    \]
    For example, in the first row $V=-1/2+O(\delta)$ and $z+bV=o(\delta)$. The scaled function tends locally in $C^1$ to $-B_j^2/8-Z(Z-B_j/2)$, evaluated at $Z=B_j/2$. In the second row the corresponding function is $A_i^2/4+Z(Z+A_i)/2$.

    The first row gives the values and derivatives of $-Z^2/2$ at the distinct column centres, and the second those of $Z^2/4$ at the row centres. On either parabola the secant between consecutive centres has slope strictly between the two tangent slopes. Thus, for small $\delta$ and then small $\eta/\delta$, the secant joining the last point of one group to the first point of the next has slope strictly between the derivative ranges on the two groups. Within a group we use the second derivative signs and the mean value theorem. This proves strict concavity of the first list and strict convexity of the second, in increasing order of $z$. The choice of $\eta$ used no lower bound on the separation of the slopes in $\cL$.

    Now fix the actual slopes. The lists are finite, so all these strict inequalities persist first for sufficiently small intercepts, obtained by shrinking the drawing, and then for sufficiently small positive $\eps$. The shrinkage also separates the copies in time, since the limiting centres were fixed before this choice. Near $W$ the coordinate $x=1-z/\omega+U$ is decreasing and strictly concave as a function of $z$ on our list. Near $D$ the coordinate $x=2+z/3+2V$ is increasing and strictly convex. Taking reciprocals of successive secant slopes, reversing the order in the first case, proves strict concavity as a function of $x$ in both cases. The slopes tend to $-\omega$ and $3$ as required.
\end{proof}

\section{Constructing the lower chain backwards}\label{sec:backwards}

Here is the second geometric ingredient of the proof. The two sets of concurrence points in \Cref{lem:array} will lie on upper chains near $W$ and $D$. Between these chains we need a lower chain. Its chords must pass through specified old junctions. At the same time the extensions of the chords of the upper chains must cross it at junctions. We first give the local construction, independently of the rest of the drawing.

\subsection{The geometry of a step}

Write $\ell_W,\ell_D$ for the two reference lines
\[
    \ell_W(x)=-\omega(x-1),\qquad \ell_D(x)=3(x-2),
\]
and let $P$ denote their intersection. Put
\begin{equation}\label{eq:geometry}
    \begin{aligned}
        x_*  & =2-\frac{\omega}{3+\omega},                         &
        P    & =(x_*,\ell_D(x_*)),                                   \\
        \rho & =\frac{\ell_D(x_*)}{x_*}=-\frac{3\omega}{6+\omega}, &
        K    & =(x_K,\rho x_K),\qquad x_K=(x_*+2)/2.
    \end{aligned}
\end{equation}
Thus $-\omega<\rho<-\omega/100$. The line from the origin to $P$ passes strictly above $\ell_W$ and strictly below $\ell_D$ at $x_K$. In particular $\slope(KD)>3$. See \Cref{fig:geometry} for the positions of these points.

\begin{figure}[htbp]
    \centering
    \begin{tikzpicture}[x=3.45cm,y=2.35cm,>=Stealth,font=\small]
        \coordinate (O) at (0,0);
        \coordinate (W) at (1,0);
        \coordinate (D) at (2,0);
        \coordinate (P) at (1.75,-.75);
        \coordinate (K) at (1.875,-.80357);
        \draw[auxline] (-.15,-.15)--(.9,.9) node[above] {$H$};
        \draw[auxline] (-.18,0)--(2.42,0);
        \draw[auxline] (0,0)--(2.17,-.93) node[right] {$z=\rho x$};
        \draw[crossing,dashed] (.25,.75)--(2.07,-1.07) node[below] {$\ell_W$};
        \draw[guide,dashed] (1.64,-1.08)--(2.26,.78) node[above] {$\ell_D$};
        \draw[pathline] (-.13,-.13)--(.5,.5)--(W)--(1.27273,-.54545)--(P)--(K)--(1.875,-.375)--(D)--(2.19,.57);
        \foreach \p in {O,W,D,P,K} \node[pt] at (\p) {};
        \node[above left] at (O) {$O$};
        \node[above] at (W) {$W$};
        \node[above left] at (D) {$D$};
        \node[above=5pt,xshift=-2pt] at (P) {$P$};
        \node[right=2pt] at (K) {$K$};
        \draw[<-,thin] (.035,-.03)--(.26,-.46) node[below] {old junctions};
    \end{tikzpicture}
    \caption{Limiting geometry for $\omega=1$. The old drawing shrinks towards $O$. The two short upper chains shrink towards $W,D$, and the junctions where their extensions cross the lower chain approach $P$. The vertical segment at $K$ represents the limit of steep entries.}
    \label{fig:geometry}
\end{figure}

A point used as a target for a new chord will be called a \emph{source}. In the iteration it is a junction in an earlier copy. The letter $M$ below counts the narrow blocks we want to draw.

\begin{lemma}\label{lem:back}
    Fix $0<\omega\le1$ and let $W_1$ be sufficiently close to $W$. Let $\BW,\BD$ be finite families of lines sufficiently close, in slope and intercept, to $\ell_W,\ell_D$ respectively. Suppose that every member of $\BW$ is on or above $W_1$. Let
    \[
        M\ge r=|\BW|+|\BD|\ge1.
    \]
    Suppose there are $J-k+gM$ sources sufficiently close to the origin, at distinct times, with all pairwise secant slopes greater than $-\omega/100$. Then one can draw a strictly convex chain from $W_1$ to $K$ with the following properties.
    \begin{enumerate}[label=\textup{(\roman*)}]
        \item It consists of a lower cell $W_1C$, followed by $M$ lower blocks of width $k-1$ from $C$ to $K$. The point $C$ is arbitrarily close to $P$.
        \item The $k$ entries at $W_1$ have slopes arbitrarily close to $-2\omega$. All remaining chords have slopes arbitrarily close to $\rho$, and each passes through its own distinct source.
        \item Each line of $\BW$ crosses downwards and each line of $\BD$ crosses upwards at one of the $M$ junctions consisting of $C$ and the joins between the narrow blocks. At the crossing its slope is strictly outside the range of incident chord slopes. There are no other contacts with the band in the open interval from $W_1$ to $K$.
    \end{enumerate}
    For any prescribed accuracy in (i) and (ii), the required neighbourhoods can be chosen independently of $M$, $r$ and the minimum distance between distinct sources.
\end{lemma}

\begin{proof}
    Order all chords other than the first $k$ entries from left to right by index midpoint, using the order of the blocks to compare different blocks. Match them to the sources in \emph{decreasing} order of time. In particular the root of each narrow block is assigned the median source in its group of $g$ sources.

    \paragraph{Choosing the junctions.}
    Start at $K$ and work to the left. From the current right endpoint draw the ray to the source assigned to the root of the next block. Stop at its first intersection with any line of $\BW\cup\BD$ not previously met. Use this point as the left endpoint of the block, and remove all lines met there from consideration. Repeat until no lines remain.

    To justify this procedure, fix $1<x_-<x_*$ close to $x_*$. Take a thin strip
    \[
        |z-\rho x|\le \tau
    \]
    about $OP$, where $O$ is the origin. At $x_-$ the first family is above the strip and the second below, with the opposite inequalities at $x_K$. This holds first for the reference lines and then for small enough $\tau$ and small enough perturbations. Put all the sources in the strip. A segment from an endpoint in the strip to a source stays in it. Whenever the endpoint has time at least $1/2$, the slope of this segment differs from $\rho$ by at most $2\tau/(1/2-\max |x_S|)$, where the maximum is over the sources $S$. We can therefore keep all these slopes strictly between the two families and below $-\omega/100$.

    At each step every remaining line has its original sign at the current endpoint and meets the ray before $x_-$ is reached. A line already met cannot cross again, by the slope inequalities. This proves termination after at most $r$ steps, including when several lines meet the same ray at one point. All the stopping points are close to $P$, since each belongs to the thin strip and to a line close to one of the two transverse reference lines. If fewer than $M$ blocks have been used, continue backwards along the assigned rays, taking positive lengths with sufficiently small total time. The last point reached is $C$.

    \paragraph{Filling the blocks.}
    We have drawn the root of each narrow block. To see why the other chords fit, consider two sources $U,V$ with $x_U<x_V$ and an endpoint $Q$ in the strip with $x_Q\ge 1/2$. By \eqref{eq:target},
    \[
        \slope(QV)<\slope(QU),
    \]
    since $\slope(UV)>-\omega/100>\slope(QU)$. The reverse matching therefore gives exactly the increasing slope order needed at each split in \Cref{sec:splitting}. Each new vertex belongs to the segment from the right endpoint of the interval being split to the source of its right child. In particular it stays in the strip. This proves inductively that every split is interior. The same comparison at a common endpoint shows that the unit edge slopes increase even across block boundaries. All slopes remain between the two families, so the prescribed intersections with the roots are still the only crossings of the band on $CK$.

    \paragraph{The first cell.}
    The secant $W_1C$ has slope near $-\omega$. Give its $k$ entries distinct slopes near $-2\omega$, increasing in midpoint order. The right root from $C$ has slope near $\rho$, so the first split is interior. At a subsequent split of an entry the shorter entry has smaller slope and the right child has larger slope. Each new vertex again lies on the segment from the right endpoint to a source. Thus all vertices other than $W_1$ remain in the strip and have time at least $1/2$. No target comparison at $W_1$ is needed. All other splits, as well as the comparison of unit slopes across $C$, follow from the same ordering of the targets.

    Every member of $\BW$ is on or above both $W_1$ and $C$, hence strictly above every interior vertex of this first cell by strict convexity. Even if equality holds at both ends, the full secant is not a chord. Members of $\BD$ are on or below $C$ and strictly below the earlier vertices, since their slopes exceed all the edge slopes. The endpoint test proves the assertion on $W_1C$. This finishes the construction.
\end{proof}

Two features of \Cref{lem:back} are worth pointing out. We do not prescribe the order in which the two families cross the chain. This is decided by the rays during the construction. Also, suppose the sources belong to a larger set of vertices near the origin with the same lower bound on secant slopes. A chord aimed at a source is strictly above every earlier vertex in this set and strictly below every later one. At its source it is therefore a downward transit, provided the incident chords have slopes greater than $-\omega/100$. We can use a vertex in this way even when it already carries other transits.

\section{The recursive construction}\label{sec:step}

We next construct the part of the arrangement on a bounded time interval. The two unbounded blocks in \Cref{lem:rank} will be added in \Cref{sec:finish}. The main point of the recursion is that a source used in one step is still available at the next step.

\subsection{Finite drawings}

A finite drawing is a sequence of blocks with some chords left undrawn. It begins and ends with an upper block on $H$, with free outer endpoints. Every vertex off $H$ is strictly below $H$. Chords with both endpoints on $H$ are \emph{deferred}. All other chords are \emph{fixed}. A contact of a fixed wire is one of its chord endpoints or a prescribed transit. We require the comparisons of \Cref{lem:rank} on the finite interval, with the convention about deferred chords given below. We leave \eqref{eq:transit} until the end.

For any $0<\alpha<1/2$ and $2<L<3$ we will be able to impose the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
    \item The fixed wires are of two types. A \emph{descending} wire has slope in $(-\alpha,\alpha)$, is above the band before its first contact and below it after its last. An \emph{ascending} wire has slope greater than $L$ and the opposite exterior signs. All descending slopes are distinct.
    \item All secants of pairs of vertices have slope greater than $-\alpha$.
    \item Each vertex on $H$ is on at most one fixed wire. We call such an incidence an \emph{anchor}. Every transit on $H$ is at a junction.
    \item We designate $m$ junctions between consecutive lower blocks as sources. They all lie off $H$.
\end{enumerate}
The names in (i) refer to the first and last signs. A descending wire can have many upward transits. For (ii) it suffices to check the successive edges.

\paragraph{The blocks on $H$.}
In an ordinary gap between successive prescribed vertices on $H$ we leave one upper block of width $k$ to be filled in later. There are also two ways of joining the part on $H$ to a chain below it. To leave $H$ for the beginning $W_0$ of an upper chain of slopes close to $-\omega$, use an upper block all of whose vertices except the last lie on $H$. Its $k$ exits start at the vertices of indices
\[
    2^{k-1}-2^a,\qquad 0\le a<k .
\]
Give them slopes near $-\omega$, slightly greater than all the slopes on the chain and strictly decreasing with the starting index. Their intersections with $H$ occur in the required order, since $W_0$ is below $H$. Put the other vertices between them on $H$. To return to $H$ from the end $D_1$ of an upper chain of slopes close to $3$, use an upper block whose vertices except the first lie on $H$. Its $k$ entries have slopes near $3$, slightly smaller than the slopes on the chain and strictly decreasing with the ending index. These too meet $H$ in the required order. There are no transits at the internal vertices of either block.

In these two blocks the successive edge slopes decrease strictly whenever one of the edges leaves or enters $H$. For example, each exit to $W_0$ lies above $H$ before its anchor and below $H$ afterwards. Its slope is larger than all the entry slopes at $W_0$. These are exactly the comparisons in an upper block, with equality allowed between edges still on $H$.

\paragraph{Perturbations.}
We keep the strict comparisons for fixed wires at the recorded vertices and make no strict comparison between two deferred chords. This convention is justified as follows. Under a small perturbation preserving the incidences off $H$, move each anchor back to $H$ along its fixed line. This is possible by transversality and (iii). The free vertices can also be chosen continuously. All strict inequalities involving fixed data persist.

At the end we replace $H$ on the bounded interval by a sufficiently shallow strictly concave graph, moving the anchors along their lines once more. We insert the missing subdivision points in the ordinary gaps on this graph. The chords with both ends on the graph lie strictly above every vertex outside their intervals. For vertices on the graph this follows by concavity, and for all other vertices by strict separation from $H$ before the perturbation. The two blocks joining the graph to the rest of the drawing now have strictly decreasing edge slopes. The same holds at joins of successive upper blocks on the graph. The fixed wires have the required signs at the inserted points by the endpoint test, since at the unperturbed position no fixed wire contains two distinct points of $H$. Equivalently, one can choose all subdivision points before bending $H$ and then use the finiteness of the list of strict comparisons.

\subsection{One step of the construction}\label{sec:onestep}

We describe a step with $q^2$ copies of a drawing having $m$ sources and $T$ fixed wires. The new lower chain will use
\begin{equation}\label{eq:M}
    M=\floor{\frac{q^2m-J+k}{g}}
\end{equation}
narrow blocks. The only numerical condition we need is $M\ge r$, where $r$ will be specified below. We verify this condition in \Cref{sec:count}.

\paragraph{Placing the copies.}
Choose $0<\omega<\alpha/3$. Fix sufficiently small tolerances for \Cref{lem:back}, including the requirement that the slopes close to $\rho$ be less than $-\omega/100$. Apply \Cref{lem:array} with $L'=(3+L)/2$ to the family of \emph{all} descending wires, choosing the input drawing with ascending slopes greater than $L'$ and descending slopes sufficiently small in absolute value. We can require the copied descending slopes to have absolute value less than $\omega/100$ and all secants of copied vertices to have slope greater than $-\omega/100$. For the latter, use (ii) in the input drawing and the increasing slope map in the proof of \Cref{lem:array}. The affine maps preserve the comparisons inside a copy, since they preserve orientation and time order along each wire and each relevant secant.

At $\eps=0$ the centres of the copies lie at distinct points of $H$. Shrink the drawing so that its image in each copy has diameter less than a hundredth of the minimum distance between centres. Then take $\eps>0$ sufficiently small and reset the anchors to $H$. The copies occupy disjoint time intervals close to the origin. At $\eps=0$ each copy preserves the lower half-plane bounded by $H$, so for small $\eps$ all vertices originally below $H$ remain strictly below $H$. Connect consecutive copies by ordinary gaps on $H$. Each copied wire has its appropriate exterior signs on all other copies. Indeed the secants from its own vertices to any vertex in a different copy have slopes close to $1$, separated from the wire's slope. This works also for arbitrarily large ascending slopes. The endpoint test takes care of the connecting intervals.

\paragraph{The upper chains.}
Take the two lists of concurrence points supplied by \Cref{lem:array}. Extend each list a little at both ends, keeping strict concavity and the respective slope bounds. Between every two successive points put an upper cell as in \Cref{lem:split}. Call the endpoints of the first chain $W_0,W_1$ and those of the second $D_0,D_1$. All the concurrence points are junctions. Each copied descending wire crosses upwards on the first chain and downwards on the second, since its slope is strictly between the two ranges. Attach the block leaving $H$ for $W_0$ and the block returning from $D_1$ to $H$ as above. Their anchors are close to the intersections of $H$ with $\ell_W$ and $\ell_D$, at times $\omega/(1+\omega)$ and $3$ respectively. In particular there is room for the first group of anchors after the copies.

Draw an upper cell from $K$ to $D_0$. Since $\slope(KD)>3$, a guide line through $D_0$ slightly steeper than all the slopes on the second chain passes above $K$. Use the steep entries of \Cref{sec:splitting}, taking all the other slopes close to the guide slope and still larger than the slopes on the second chain. Thus the whole ascent from $K$ through $D_1$ is strictly concave and every nonentry of $KD_0$ is close to $\ell_D$.

\paragraph{The lower chain.}
Form the following two families of fixed lines.
\begin{itemize}
    \item $\BW$ consists of the chords from $W_0$ to $W_1$ and the $k$ exits to $W_0$ from the block leaving $H$.
    \item $\BD$ consists of the chords from $D_0$ to $D_1$, the $J-k$ nonentries of $KD_0$ and the $k$ entries from $D_1$ into the block returning to $H$.
\end{itemize}
These lines are as close as required to $\ell_W$ and $\ell_D$ respectively. Concavity puts every line of $\BW$ on or above $W_1$. Put $r=|\BW|+|\BD|$. Assuming $M\ge r$, choose any $J-k+gM$ of the $q^2m$ copied sources and apply \Cref{lem:back}. This draws the lower chain from $W_1$ to $K$ and assigns a transit to each line of $\BW\cup\BD$. The $M$ junctions from $C$ up to but excluding $K$ are new sources. We retain all $q^2m$ old ones, including those just used.

\subsection{Verification of the step}\label{sec:checks}

We check where the extensions of the wires go. On a strictly concave or convex part of the drawing the local comparisons follow from \Cref{lem:order}. It remains to compare wires with the other parts of the drawing.

\paragraph{Copied wires.}
A copied descending wire lies below the block leaving $H$ since it is below both endpoints, its crossing on the first chain being strictly later. It is above $W_1$ and $K$, hence above the entire convex chain between them. It stays above the ascent until its crossing on the second chain, by the slope gap. It is then below the drawing through the return to $H$. A copied ascending wire stays above all the new parts. Indeed its slope is greater than $2$, the copies are close to the origin and the new vertices lie on or below $H$. The latter assertion follows from the positions of the chains, the guide for $KD_0$ and the construction of the two blocks incident with $H$.

\paragraph{Chords of the lower chain.}
The $k$ entries at $W_1$ have slope near $-2\omega$. They are above all earlier vertices, by comparison backwards along the first chain, the block leaving $H$ and the copies. Each other chord is aimed at a copied source. By the secant comparison following \Cref{lem:back} it is above all earlier vertices of the copies and below all later ones. At its source its slope is smaller than every incident chord slope. It lies below the block leaving $H$ and the first upper chain, by comparison at the anchors and at $W_1$ and the slope gap along the chain. After its active interval each lower chord has the exterior sign given by convexity and it stays below the ascent from $K$.

\paragraph{Chords of the upper chains.}
The lines of $\BW$ are above the copies. They have the upper-block comparisons through $W_1$, cross downwards as prescribed in \Cref{lem:back} and remain below the ascent. The lines of $\BD$ are below the copies and the first chain. After crossing upwards on the lower chain they have the upper-block comparisons through the return to $H$. In particular they are on or above the last anchor and strictly above $H$ afterwards. The steep entries at $K$ come from below every earlier vertex and end above the drawing, by their large positive slopes and concavity on the ascent.

\paragraph{Junctions and slopes.}
At $W_1$ every entry has smaller slope than every exit. At $K$ every entry has larger slope than every exit. All other entry and exit comparisons follow from strict curvature, subject to the convention on $H$. At a reused source, the new transit need only be compared with the incident chords. There is no condition on its order relative to earlier transits. Thus the only conditions on the transits still to be imposed are the numerical equalities \eqref{eq:transit}.

The copied descending wires, the lines of $\BW$ and the lower chords are descending, with slopes of absolute value less than $3\omega$. The other fixed wires are ascending with slopes greater than $L$. This gives the desired bound on all secant slopes as well. Add an ordinary gap at either outer end if needed. Distinct fixed chords give distinct lines by the strict comparisons on an open interval where one is active. To separate any equal descending slopes, apply the projectivity
\[
    (x,z)\longmapsto \frac{(x,z)}{1+\xi(z-x)}.
\]
It fixes $H$ pointwise. For any pair of distinct fixed lines at most one value of $\xi$ sends their intersection to infinity, since neither is parallel to $H$. A sufficiently small generic $\xi$ preserves all strict comparisons, time orders and slope bounds on the finite interval.

\subsection{Starting the recursion}

For the initial drawing use no copies. Take just one upper cell near each of $W,D$, with no concurrence points. Use $M_0=J^2$ narrow blocks and take $gM_0+J-k$ distinct vertices on $H$ very close to the origin as the targets in \Cref{lem:back}. These are junctions separated by ordinary gaps. Each receives just one fixed wire and will never be used again as a target. All the preceding checks apply, with the target secants now of slope $1$. There are $3J+k\le M_0$ lines in the two families. This gives $m_0=M_0$ sources off $H$.

To clarify the order of choices, at any fixed depth we first prescribe $\alpha,L$ and choose $\omega$ and the tolerances in the current step. The spacing parameter $\delta$ in \Cref{lem:array} determines how small a slope bound to request at the preceding depth. Only after obtaining that drawing do we choose the homothety, using the actual gaps between its descending slopes. Then we choose $\eps$, reset the anchors and construct the upper and lower chains. The uniformity in \Cref{lem:back} is important here, since the distances between the concurrence points may be arbitrarily small.

\section{Counting the available junctions}\label{sec:count}

The reason for iterating the finite construction is that deferred chords are expensive at the last step. Each will require a crossing on the second upper chain. The number of deferred chords grows by a factor close to $q^2$ per step. The number of sources grows by a slightly larger factor, since we keep the old sources and gain one for every $g$ targets, apart from a bounded loss.

Let $m_i,T_i,B_i$ count respectively the sources, the fixed wires and the deferred chords after $i$ applications of the step to the initial drawing. Put
\begin{equation}\label{eq:params}
    q=16J^3,\qquad \beta=1+\frac1g,\qquad
    h=\ceil{\frac{\ln(256J^4)}{\ln\beta}} .
\end{equation}

\begin{proposition}\label{prop:count}
    The construction can be carried out to depth $h$. For $0\le i\le h$ we have
    \begin{equation}\label{eq:counts}
        T_i\le 4Jm_i,\qquad
        \tfrac12 J^2(\beta q^2)^i\le m_i\le J^2(\beta q^2)^i.
    \end{equation}
    In particular, at the last depth we have
    \begin{equation}\label{eq:small}
        B_h/m_h\le 1/(64J^2),\qquad m_h\ge128J^6q^{2h}.
    \end{equation}
\end{proposition}
\begin{proof}
    The initial drawing has
    \[
        m_0=J^2,\qquad T_0=gm_0+4J+2k,\qquad
        B_0\le j(gm_0+J-k+4)\le J^2m_0.
    \]
    Indeed, besides the $gm_0$ chords in the narrow blocks, we have four cells and $2k$ fixed chords incident with $H$. For the deferred chords we allow one ordinary block per initial target and four more blocks, including the two joining $H$ to the upper chains.

    Write $M_{i+1}$ for the number of new sources at step $i+1$. By \eqref{eq:M} we have
    \begin{equation}\label{eq:grow}
        M_{i+1}=\floor{(q^2m_i-J+k)/g},\qquad
        m_{i+1}=q^2m_i+M_{i+1},
    \end{equation}
    provided $M_{i+1}\ge r$. Each upper chain has at most $qT_i$ concurrence points and hence at most $qT_i+1$ cells. Adding the $J-k$ nonentries from $KD_0$ and the $2k$ fixed chords incident with $H$ gives
    \begin{equation}\label{eq:demand}
        r\le 2JqT_i+4J.
    \end{equation}
    Since $g=(J-2)/4$ and $k\ge3$, the loss in $M_{i+1}$ from the first cell and rounding is less than $5$. In particular
    \[
        M_{i+1}\ge q^2m_i/g-5\ge q^2m_i/J .
    \]
    Assuming $T_i\le4Jm_i$, which holds for $i=0$, we obtain
    \[
        \frac{r}{q^2m_i/J}
        \le \frac{8J^3}{q}+\frac{4J^2}{q^2m_i}<1 .
    \]
    Thus there are enough sources.

    Besides the copies and the two families, we have $k$ steep entries at $K$, $k$ entries at $W_1$ and at most $q^2m_i$ chords with assigned targets. Also, we use at most $q^2-1$ connecting gaps and at most six new blocks incident with $H$ at the ends. Therefore
    \begin{align}
        T_{i+1} & \le q^2(T_i+m_i)+2JqT_i+5J,\label{eq:T} \\
        B_{i+1} & \le q^2B_i+3Jq^2.\label{eq:B}
    \end{align}
    Dividing \eqref{eq:T} by $q^2m_i$ gives
    \[
        \frac{T_{i+1}}{q^2m_i}\le 4J+1+\frac{8J^2}{q}
        +\frac{5J}{q^2m_i}<4J+2
        <4J+4\le\frac{4Jm_{i+1}}{q^2m_i}.
    \]
    This proves the induction, with bounds independent of the slope tolerances.

    By \eqref{eq:grow}, $0\le \beta q^2m_i-m_{i+1}<5$. Upon dividing by $(\beta q^2)^{i+1}$ and summing, the total loss is at most $5/(\beta q^2-1)$. This proves \eqref{eq:counts}. Similarly \eqref{eq:B} gives $B_i/q^{2i}\le B_0+4J$. It follows that
    \[
        \frac{B_h}{m_h}\le 4J^2\beta^{-h}\le\frac1{64J^2}.
    \]
    The other bound in \eqref{eq:small} follows from $\beta^h\ge256J^4$.
\end{proof}

\section{Completing the sweep}\label{sec:finish}

We apply the array construction once more to $q^2$ copies of the depth $h$ drawing. This time we take
\[
    \omega=1,\qquad P=(7/4,-3/4),\qquad K=(15/8,-45/56),
    \qquad \rho=-3/7 .
\]
Our aim is to make the two ends of the band consist of parallel wires of slope $s=3/2$. We describe the changes to \Cref{sec:onestep} in the order in which the wires are drawn. We use no further projective change of coordinates.

\subsection{The left end}

Choose the copies with the same tolerances as before, now with the copied descending slopes in $(-1/100,1/100)$. Keep the secant slopes of the vertices of the copies greater than $-1/100$. Construct the first upper chain, with endpoints $W_0,W_1$, through the first concurrence points of the array.

Begin the finite drawing at $A=(-1,-1)$, join it to the copies on $H$ and use the usual block leaving $H$ for $W_0$. The latter has anchors near $x=1/2$. Now replace $H$ by
\[
    z=x-\nu(x+1)^2
\]
for a sufficiently small $\nu>0$. This keeps $A$ fixed. Move the anchors and fill \emph{all} the deferred blocks as in \Cref{sec:step}. Write $L_0$ for the number of chords now drawn with both ends on the curved graph. These lines all have slopes close to $1$ and intercepts close to zero. They lie strictly above the vertices outside their own intervals up to $W_1$ and also above the region where we will draw the lower chain.

\paragraph{The first unbounded cell.}
Prepend an upper cell ending at $A$, with its first endpoint at $-\infty$. The dyadic intervals are those of an ordinary cell with only the first vertex removed to infinity. The $k$ entries are parallel of slope $s$. Prescribe the other slopes in strictly decreasing midpoint order very close to $11/10$, above the initial slopes at $A$ and below $s$.

To split the cell, move a short positive distance backwards along the right root from $A$. Put the longest parallel entry through the point reached. Split the remaining unbounded block in the same way, going backwards on the prescribed right child and putting the next parallel through the new point. Continue until the first unit interval is reached. All bounded splits are given by \Cref{lem:split}. The finite vertices can thus all be taken arbitrarily close to $A$.

The intercepts of the entries are close to $1/2$ and strictly decrease with interval length. Indeed, the secant joining any two finite endpoints of entries has slope less than $s$. Each parallel is strictly above every vertex after its endpoint and below every earlier finite vertex. For any nonparallel chord the required comparison on the far left follows from its slope being smaller than $s$. Together with strict concavity on the finite part this proves the comparisons of \Cref{lem:order} for the first block, including the order of its active parallels. The edge slopes decrease strictly through $A$.

\subsection{Crossings on the second upper chain}

In an internal step the second upper chain is a short arc near $D$. Here we continue it to time $5$. Start just before the first of the prescribed array points near $D$, at a point $D_0$, and draw a strictly concave graph through these points with slopes arbitrarily close to $3$. For example, on each interval between consecutive points add a small positive multiple of $(x-a)(b-x)$ to the secant, where $a,b$ are the endpoint times. Choose the changes in derivative at each end less than a third of the neighbouring secant drop. Extend at the two ends with strictly decreasing derivatives in the permitted range. This graph can be made uniformly as close as desired to $z=3x-6$ on its whole domain.

Each of the $L_0$ chords just drawn on the curved graph near $H$, as well as every wire of the first unbounded cell, crosses downwards on the extended graph exactly once. Indeed, in the limit the intersection times are as follows.
\[
    \begin{array}{l|c|c}
        \text{type of wire}                        & \text{limiting equation} & \text{intersection time} \\ \hline
        \text{chord near }H                        & z=x                      & 3                        \\
        \text{nonparallel chord of the first cell} & z=11x/10+1/10            & 61/19                    \\
        \text{parallel entry of the first cell}    & z=3x/2+1/2               & 13/3
    \end{array}
\]
All three times lie strictly between $2$ and $5$, and the slopes are strictly less than those of the graph. Use each intersection and each prescribed array point as a junction, counting coincident points only once. Insert an upper cell between every two successive points, including the two endpoints. The slope gaps show that the crossings retain their directions. In particular every additional crossing is a downward transit. Put the steep-entry cell between $K$ and $D_0$ as before.

To check the signs up to these crossings, observe that every wire of the first cell lies on or above $A$ and has slope strictly greater than the slopes on the curved part near $H$. It therefore clears the copies and the first upper chain from above. The chords near $H$ have the same clearance after their respective intervals. Both types are above the lower chain by their signs at $W_1$ and $K$ and convexity. Between $K$ and their downward crossings, compare backwards from the crossings using the larger slopes of the ascent.

\paragraph{The last unbounded cell.}
From the endpoint at time $5$, close to $(5,9)$, append an upper cell with last vertex at $+\infty$. The $k$ exits are parallel of slope $s$. Prescribe the remaining slopes in strictly decreasing midpoint order close to $3$, below the incoming slopes and above $s$. Each time we split an unbounded interval we go a short distance forward along the left child and draw the parallel right child through the split. Fill the bounded intervals as before. All finite vertices of this cell can be taken arbitrarily close to $(5,9)$.

Here the parallel intercepts are close to $3/2$, with the longest exit lowest, since the finite secants have slope greater than $s$. The same endpoint comparisons as for the first cell give \Cref{lem:order}. Every right parallel is strictly above every left parallel. We check that it is also above the earlier band. Up to the downward crossing of the highest left parallel, that left parallel is either the highest active entry or on or above the band. From that crossing to the start of the right parallel all finite edge slopes exceed $s$. Comparing backwards from its starting point proves the assertion on the rest of the interval. This also covers the part of the second chain after the last crossing.

\subsection{The last lower chain}

Include the $J-k$ nonparallel chords of the right unbounded cell in $\BD$ in place of the return block from $D_1$ to $H$. All these lines are close to $\ell_D$, even when extended back to the region near $P$. The points at which we need the extra crossings on the second chain have already been fixed, so we know both families before applying \Cref{lem:back}.

There are at most $qT_h$ array points on either chain and at most $L_0+J$ additional crossings on the second chain. Counting one more cell than the number of prescribed interior points on each chain, the $k$ exits to $W_0$ and the nonentries of $KD_0$ and nonparallel chords of the right cell, we obtain
\[
    L_0\le q^2B_h+3Jq^2,\qquad
    r\le J(2qT_h+L_0+J+4).
\]
Using \eqref{eq:counts} and \eqref{eq:small} gives
\[
    \frac{r}{q^2m_h/J}
    \le\frac{8J^3}{q}+J^2\frac{B_h}{m_h}
    +\frac{3J^3}{m_h}+\frac{J^2(J+4)}{q^2m_h}<1 .
\]
Thus $M=\floor{(q^2m_h-J+k)/g}$ is at least $r$. The sources are off $H$, so the perturbation of $H$ has left their positions unchanged. Applying \Cref{lem:back} now gives the entire chain from $W_1$ to $K$.

\paragraph{Verification at the ends.}
The checks in \Cref{sec:checks} apply between the copies and the ascent from $K$. We give the remaining exterior comparisons.

\begin{itemize}
    \item Copied ascending wires are below the left cell and above the whole extended second chain. For the latter, each copied ascending wire passes through a point arbitrarily close to the origin and has slope greater than $2$. Its height near $2\le x\le5$ is therefore at least $2x-o(1)$, whereas $3x-6\le2x-1$ on this interval. The strict margin persists on the short finite part of the last cell, after which we compare with slope $s$. Copied descending wires are above the left cell and below the last cell by their small slopes and the positions of the copies.
    \item The lines of $\BW$ and the lower chords have slopes less than $s$. They are above the left cell, by comparison at $A$ and the edge slopes of that cell, and below the right cell. The lines of $\BD$ are below the entire left part before their upward crossings on the lower chain. After these crossings they satisfy the upper-block comparisons along the ascent and through the last cell. The steep entries at $K$ are below the left cell and above the right cell.
    \item The chords near $H$ are above the left cell before their intervals, by the slope gap at $A$, allowing equality for entries at $A$. After their downward crossings they stay below the drawing, as do the wires of the first cell. This uses the slopes on the ascent and the fact that the final parallel intercepts exceed the initial ones.
\end{itemize}

We have obtained distinct chord lines with the required signs and incident slope orders. At every junction add compensating wires as in \Cref{sec:ranks} to impose \eqref{eq:transit}. In each lower chain we need one more upward than downward transit at $C$ and one more downward than upward at $K$. Everywhere else the two numbers must agree. These wires can be added in the final coordinates, simultaneously for all the copies. The only wires of slope $s$ are the initial entries and final exits. By \Cref{lem:rank} the dual point set is $k$-unbalanced. It is noncollinear, since the arrangement contains a parallel pair and a wire of a different slope.

\subsection{Size and coordinates}

\begin{proof}[Proof of \Cref{thm:construction}]
    The number $p$ of chords, before compensation, satisfies
    \[
        p\le q^2T_h+L_0+J+r+3k+q^2m_h\le6Jq^2m_h.
    \]
    Here $J$ counts the first unbounded cell, and $3k$ allows for the entries at $W_1$, the entries at $K$ and the final parallel exits. The last inequality follows from \eqref{eq:counts}, \eqref{eq:small} and $r\le q^2m_h/J$.

    A chord has at most one transit at the step in which it is drawn. Each subsequent array adds at most two, and there are at most $h+1$ arrays. A deferred chord has just its one final transit. Thus there are at most $(2h+3)p$ transits before compensation. We need at most this many compensating wires plus two per lower chain to allow for the width changes. There are fewer than $p$ such chains. The resulting set $S$ therefore satisfies
    \begin{equation}\label{eq:explicit}
        N(k)\le |S|\le (2h+6)p
        \le 12(h+3)J^3q^{2h+2}\beta^h .
    \end{equation}
    By \eqref{eq:params} and $g=(J-2)/4$,
    \[
        h=J\ln J+O(J),\qquad \ln q=3\ln J+O(1).
    \]
    Hence
    \begin{align*}
        \ln |S| & \le (2h+2)\ln q+h\ln\beta+O(\ln J) \\
                & =6J(\ln J)^2+O(J\ln J) \\
                & =12(\ln 2)^2 k^2 2^k+O(k2^k),
    \end{align*}
    since $J=2^{k+1}-2$.

    Finally, the choices can be made rational. The array, the projective change of coordinates and the splits use rational functions of parameters subject to strict inequalities. In the backwards construction we take intersections of rational lines, keeping all ties at a first intersection. When bending $H$, replace the finitely many exact points on the curved graph by nearby rational points along their individual fixed lines, choosing the free points rationally as well. This preserves strict concavity and every strict comparison. The same argument applies to the extra junctions on the extended second chain. A point prescribed by two distinct rational lines is already rational, and one prescribed by just one line can be moved along it. These choices precede the construction of the cells incident with the junctions. We may also choose rational slopes for the compensating wires. A common dilation of the dual points now gives $S\subset\ZZ^2$. The construction for $k=3$ covers the two smaller positive values.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
    We use the idea of adding pairs of points at opposite ends of a spanned line, as in \cite{CL25}*{Section~1}. In our dual picture we can increase the size by any even number. At a single junction add as many pairs of opposite transits as necessary, choosing distinct extreme rational slopes as for the compensating wires. This preserves \eqref{eq:transit} and all the hypotheses of \Cref{lem:rank}.

    For sufficiently large $n$, put $y=\log_2\log_2 n$ and $k=\floor{y-2\log_2 y-C}$, where $C$ is an absolute constant. Since
    \[
        (k+1)^2 2^{k+1}\le 2^{1-C}\log_2 n
    \]
    for large $n$, \Cref{thm:construction} with $k+1$ gives a set of at most $n$ points when $C$ is sufficiently large. Pad it to size $n$ or $n+1$ according to parity. In the second case delete a point. Every line still spanned was spanned before the deletion and loses at most one unit of imbalance. Scaling to integer coordinates if necessary gives the result.
\end{proof}

\section{Concluding remarks}

The construction gives $\log_2\log_2 N(k)\le k+2\log_2 k+O(1)$. The factor $2^k$ in $\ln N(k)$ comes from the number of chords in a block. Of the two factors of order $k$, one comes from the growth in the number of copies per step and the other from the number of steps needed to make the deferred chords sufficiently sparse.

\begin{problem}
    Is $\mu(n)=(1+o(1))\log_2\log_2 n$?
\end{problem}

There is also a question about the size of the collinearities. Any $k$-unbalanced set of $n$ points has at least $k+1$ points on a line. Indeed, sweep the projection order through a half-turn, starting in a generic direction. Since the order reverses, some reversal must move a point across the cut just after position $\floor{n/2}$. If that reversal has length $a$, its imbalance is at most $a-1$ (and at most $a-2$ for even $n$). In our construction many more points can be collinear, because a single junction accommodates an entire row or column of copies.

\begin{problem}
    Is there an absolute constant $C$ such that for every $k$ there is a $k$-unbalanced set of at least two points with at most $Ck$ points on any line?
\end{problem}

The use of rational parameters gives no useful control on the size of the coordinates after clearing denominators. In particular, the homothety in \Cref{lem:array} depends on the minimum gap between the actual slopes of the input lines.

\begin{problem}
    Do there exist constants $c,C>0$ such that, for every sufficiently large $n$, there is a set of $n$ points in $\{1,\ldots,\floor{n^C}\}^2$ with minimum imbalance at least $c\log\log n$?
\end{problem}

\bibliography{main}

\end{document}